\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Composition and local-to-global bounds}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Composition and Local-to-Global Bounds for Synchronized Algebraic Proofs},
  pdfkeywords={proof complexity, polynomial calculus, clause exchange, local consistency, composition, case rank}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\I}{C_{\mathrm{int}}}
\newcommand{\Cse}{C_{\mathrm{case}}}
\newcommand{\lam}{\lambda_S}
\newcommand{\kap}{\kappa_S}
\newcommand{\sfld}[1]{\lambda_{\{#1\}}}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\W}{W_{K,d}}

\newcommand{\sol}{\operatorname{Sol}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\begin{document}
\title{Composition and Local-to-Global Bounds\\[2pt]
for Synchronized Algebraic Proofs}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
How much proof width is lost when each module first summarizes
its constraints on the shared variables? Width bounds the number
of coordinates in each term of a derived function.
Several finite fields can exchange exclusions of partial assignments.
Let \(h\) be the minimum width of a global refutation and let \(b\)
bound the number of boundary coordinates per module. If modules send
their exclusions to a common boundary calculation without feedback,
the least common width \(\tau\) satisfies
\(h\le\tau\le\max\{h+b,bh\}\).
We prove the bound by combining local spaces of consequences, even
when a surviving boundary assignment has no extension to a solution.
On a join tree the additive bound \(h+b\) is sharp. On cyclic networks
of ternary Boolean constraints, the ratio \(\tau/h\) can grow linearly
in \(b\). For disjoint systems we determine the full consequence
space by a filtered tensor product formula. Finally, for fixed clause
and interface widths, if a Boolean system has linear case-rank width,
a module, a restricted module or the boundary retains this width
up to an additive constant.
\end{abstract}


\section{Introduction}

Consider a collection of constraint systems with private variables
and shared boundary variables. One way to decide their conjunction is
to project the solutions of every system onto its boundary and then
solve the resulting smaller problem. This can require solving each
module in full. In a proof of bounded width, a module may be able to
exclude only some of its impossible boundary assignments. Can the
information that remains still be used to recover a global proof?

A small example illustrates the difficulty. Take the two Boolean modules
\[
 F_1=(\neg x\vee a)\wedge(\neg x\vee b)\wedge(\neg a\vee\neg b),
 \qquad F_2=(x).
\]
Globally one can set \(x=1\) and obtain the conflict at once.
Locally, \(F_1\) must prove an assertion about \(x\) before learning
the value imposed by \(F_2\). We show that the global calculation
works at width two. Producing a sufficient local summary requires
width three (Example~\ref{ex:bit}).

We consider a fixed nonempty finite set \(S\) of finite fields.
Starting from the indicators of forbidden assignments, each field
uses linear combinations and multiplication by coordinate indicators
to derive functions that vanish on solutions.
Only exclusions of local assignments are passed between fields.
The least level deriving the constant \(1\) is the
\emph{synchronized width} \(\lam\). The level bounds the number of
coordinates in each term of a function. The function itself may
depend on many more coordinates.

\subsection{Main results}

Write \(F=\bigwedge_j F_j\) on \(X=\bigcup_j X_j\), where \(X_j\)
is the coordinate set of \(F_j\). Fix \(B\subseteq X\) containing
all shared coordinates. Write \(B_j=B\cap X_j\), \(b=\max_j|B_j|\).
We use a common lower bound \(r\ge1\) on proof levels, at least the
maximum input arity. At \(d\ge\max\{r,b\}\) run the closure of each
module separately, keep the assignments on \(B_j\) it cannot exclude, and run the
same closure on the system of these relations on \(B\). Stop if any
calculation detects a contradiction. The least successful level is
the \emph{one-pass width} \(\tau\). The two stages use the same
budget and there is no return of information to the modules.
A \emph{join tree} is a tree on the modules in which the nodes
containing any given boundary coordinate form a connected subtree.

\begin{theorem}[One-pass width]\label{thm:main}
For every inconsistent system of finite relations, if \(h=\lam(F)\),
then
\begin{equation}\label{eq:main}
                 h\le \tau\le\max\{h+b,bh\}.
\end{equation}
If the \(B_j\) admit a join tree, \(\tau\le h+b\).
For every \(b\ge1\) there is a two-module example over \(\F_3\)
with \(\tau=h+b\) and input arity \(b+3\). With ternary Boolean constraints and
any fixed nonempty set of finite fields of odd characteristic, there
are cyclic families with \(h\) and \(b\) both unbounded and
\(\tau/h=\Theta(b)\).
\end{theorem}

The upper bound comes from a statement about \emph{failure} of the
two stages. From their surviving rows we construct an obstruction
to a global refutation. Taking a tensor product over actual solutions
would miss two possibilities. A local row may lack a witness in the
interior, and the boundary relations may have no common solution.
We use a separate quotient for each surviving row. Taking a further
quotient of its coefficient functions accounts for the boundary.
Theorem~\ref{thm:glue} also compares the tables of surviving tuples,
and Corollary~\ref{cor:one} refines~\eqref{eq:main} using the actual
pattern of overlaps.

For disjoint components, Theorem~\ref{thm:tensor} identifies the
whole space at each field and each level. Both width and the two
decision-tree profiles considered below take the minimum of the
component values. At a shared separator, put
\(\ell=\max_a\min_j\lam(F_j|_{a|_{B_j}})\), taking all assignments
to \(B\). The resulting bounds are
\[
                \ell\le\lam(F)\le\ell+|B|.
\]
This estimate counts all boundary variables. Equation
\eqref{eq:main} can be useful even when \(|B|\) is nearly the full
number of variables.

Finally consider proofs by cases on \(n\) original Boolean bits.
A leaf may choose its own field but cannot use messages sent by other
leaves. The \emph{case-rank width} \(k=\kap(F)\) balances the
Strahler rank of the tree against the level needed by the individual
fields at its leaves. For \(k>\max\{r,b\}\), where \(r\) bounds the
input clause width, the first successful one-pass test exposes a subproblem
of case-rank width at least
\[
                        k-\left\lfloor bn/k\right\rfloor .
\]
Section~\ref{sec:transfer} gives a corresponding bound on total proof
cost with every leaf certificate charged. The number of modules and
the sum of their sizes do not enter these bounds.

\subsection{Position relative to earlier work}

Our closure rules draw on bounded-degree polynomial
calculus~\cite{CEI} and its twin-variable version~\cite{ABRW}.
For disjoint ordinary polynomial systems, Hakoniemi's proof of the
feasible disjunction property uses products of reduction operators
\cite[Theorem 3]{Hak}. A fixed-field degree minimum is also recorded
for formal PC and PCR in~\cite{CSL}. Our disjoint result concerns
filtered spaces of functions, including products that return to the
budget by cancellation. We identify all consequences at that level
and check that the resulting spaces respect cross-field exclusions.

Acyclic joins and their local consistency properties are
classical~\cite{BFMY,Y}. Consistency reductions and algebraic proof
simulations provide other ways to pass between constraint
systems~\cite{DO,AO}. The simulation of primitive positive definitions
in~\cite[Section 4.5]{AO} can choose a witness for each extendible row.
Conneryd, Ghannane and Pang~\cite[Lemma 3.1]{CGP} obtain consistent
local maps from nonzero images under a pseudo-reduction. Here the central
problem is to assemble many local quotient spaces over a boundary
that may itself be inconsistent. The simultaneous control of the
interior and boundary levels is essential for this application.

The tree rank and the use of stopping classes in search trees have
a long history~\cite{DM,Kul,SS}. Conditioning on a separator is also
related to combining two restrictions in polynomial calculus
\cite{CEI,IPS}. We use these ingredients to track a degree-dependent
stopping rule through a network of summaries. The cost analysis charges both the queries and the work of
rebuilding a boundary premise in the field chosen at a leaf.

\section{Local consequences over several fields}\label{sec:closure}

Let \(X\) be a finite coordinate set, \(D_i\) a finite nonempty domain
for \(i\in X\), and \(D_U=\prod_{i\in U}D_i\). A system \(F\) is a
conjunction of relations on subsets of \(X\). Its arity is at most
a fixed integer \(r\ge1\). A forbidden row \(a\in D_U\) has indicator
\[
 e_{U,a}(x)=\prod_{i\in U}[x_i=a_i],\qquad
 e_{\varnothing,\varnothing}=1 .
\]
We call an assignment on a specified set of coordinates a \emph{row}.
We view its indicator in the function space \(K^{D_X}\) over any
\(K\in S\). Let \(R_{K,d}(X)\) be the span of functions depending on
at most \(d\) coordinates. We write \(R_d\) when the field and variables
are understood. A function \emph{local on \(U\)} depends only on \(x|_U\).

\begin{definition}[Synchronized closure]\label{def:closure}
At any integer \(d\ge r\), let \((\W(F))_{K\in S}\) be the least
family of subspaces of \(R_{K,d}(X)\) satisfying the following rules.
\begin{enumerate}
\item Each forbidden input indicator belongs to every \(\W(F)\).
\item If \(f\in\W(F)\), \(\delta=[x_i=c]\), and \(\delta f\in R_{K,d}(X)\),
then \(\delta f\in\W(F)\).
\item If \(e_{U,a}\in\W(F)\) and \(|U|\le d\), the same row indicator
belongs to \(W_{L,d}(F)\) for every \(L\in S\).
\end{enumerate}
Detection means \(1\in\W(F)\) for some, hence every, field. Define
\(\lam(F)\) as the least detecting \(d\), or \(\infty\) if none exists.
For \(|U|\le d\) set
\[
        C_d^F(U)=\{a\in D_U:e_{U,a}\notin\W(F)\}.
\]
The set is independent of \(K\). It is empty at a detecting level.
\end{definition}

Products in rule (ii) are evaluated as functions. The notation
\(W_{K,d}\) suppresses \(S\). In a single-field test we recompute
the least space with \(S=\{K\}\), since a component of the joint
closure may already have received messages. We keep \(r\)
unchanged under restrictions and disjoint composition. For \(d\ge|X|\)
the ambient space is full, even when \(X=\varnothing\). An input
forbidding the empty row detects at the baseline.

\begin{lemma}[Local tests]\label{lem:local}
The closure exists and increases with \(d\). Detection at
\(\max\{r,|X|\}\) is equivalent to inconsistency. At a nondetecting
level the tables are nonempty, obey the input relations and satisfy
\[
 \pi_U C_d^F(V)=C_d^F(U)\quad(U\subseteq V,\ |V|\le d).
\]
For \(f\) local on \(U\), \(|U|\le d\),
\begin{equation}\label{eq:zero}
           f\in\W(F)\quad\Longleftrightarrow\quad
           f(a)=0\quad\text{for all }a\in C_d^F(U).
\end{equation}
These table properties hold also for any family satisfying the
three rules and excluding \(1\), using its own tables.
\end{lemma}
\begin{proof}
Intersections preserve the rules. One can generate the least family by
successively enlarging spans, and every step remains legal at higher
levels. Evaluation at any solution annihilates the closure. If there
is no solution, each complete tuple extends a forbidden input tuple
and its indicator is obtained by multiplication at full level. Summing
gives \(1\).

An excluded indicator has all its extensions excluded, and the sum of
the extension indicators is the original one. These two observations
give equality of projections. An empty table would give \(1\) on
summing. Expand a local function that vanishes on the table in the
excluded indicators. Conversely, multiply a consequence local on \(U\)
by all factors of a surviving indicator on \(U\). The result
\(f(a)e_{U,a}\) forces \(f(a)=0\).
\end{proof}

\hl{Computing a level}
Choose a reference value in each domain. The constant and the
nonreference indicators are a basis in one coordinate. Their tensor
products form a basis of the function space. A basis product has
\emph{weight} equal to the number of nonconstant factors, and those of
weight at most \(d\) form a basis of \(R_d\). For a given multiplier
\(\delta\), compute the nullspace of the weight-\((d+1)\) part of
multiplication on the current span. Adjoin the products of a basis
of this nullspace. Testing just the current basis vectors separately
could miss cancellations. Test the tuple indicators for membership
and transfer the exclusions. Stop when a full sweep changes no dimension.
In the running-time bounds, assume the relations are given explicitly
or that membership of a row is decidable in polynomial time.
For domain sizes at most \(D\), the number of basis vectors and the
number of tuple tests per field are each bounded by
\[
 T_d(n)=\sum_{j=0}^{\min(n,d)}\binom nj D^j,\qquad n=|X|.
\]
There are at most \(|S|T_d(n)\) independent insertions and
\(T_{d+1}(n)\le(1+nD)T_d(n)\). Thus the procedure is polynomial in
\(T_d(n)\) and the input length for fixed \(S,D\).

\begin{lemma}[Top support]\label{lem:top}
Let \(\delta=[x_i=c]\) be nonconstant. If \(f,\delta f\in R_h\),
every weight-\(h\) basis product with nonzero coefficient in \(f\)
involves \(i\).
\end{lemma}
\begin{proof}
Write \(f=f_0+\sum_{a\ne a_*}[x_i=a]f_a\) with coefficients independent
of \(i\) and \(a_*\) the reference value. The \(f_a\) have weight
at most \(h-1\). The weight-\((h+1)\) part of \(\delta f\) is the
tensor of the nonconstant part of \(\delta\) with the weight-\(h\)
part of \(f_0\). The first factor is nonzero, so the second must vanish.
\end{proof}

\begin{lemma}[Restriction and lifting]\label{lem:guard}
For a partial assignment \(\rho\) on \(J\), evaluation sends
\(W_{K,d}(F)\) into \(W_{K,d}(F|_\rho)\). In the other direction,
\[
 g\in W_{K,d}(F|_\rho)
 \quad\Longrightarrow\quad
 e_{J,\rho}g\in W_{K,d+|J|}(F).
\]
\end{lemma}
\begin{proof}
Restrict a derivation step by step. A tuple becomes zero or a tuple
on the remaining variables and a multiplier becomes a constant or a
coordinate indicator. To lift a restricted input, multiply the original
indicator by the missing factors of the guard \(e_{J,\rho}\).
Linear operations commute with guarding. Multiplication lifts because
the guarded result lies in \(R_{d+|J|}\). A guarded tuple is again
a tuple, so the transfer rule lifts as well.
\end{proof}

\section{Disjoint products and shared separators}\label{sec:product}

Write \(F_X\sqcup F_Y\) for conjunction on disjoint sets of coordinates.
Fix \(K,d\) and abbreviate \(R^X_a=R_{K,a}(X)\) and
\(W^X=W_{K,d}(F_X)\), with analogous notation for \(Y\).
All tensor products are over the field in use.

\begin{theorem}[Filtered product]\label{thm:tensor}
For satisfiable or inconsistent factors and every \(d\ge r\),
\begin{equation}\label{eq:tensor}
 W_{K,d}(F_X\sqcup F_Y)=
 \sum_{a+b\le d}\left(
 (W^X\cap R^X_a)\otimes R^Y_b+
 R^X_a\otimes(W^Y\cap R^Y_b)\right).
\end{equation}
Consequently
\begin{align}
 C_d^{F_X\sqcup F_Y}(U)
   &= C_d^{F_X}(U\cap X)\times C_d^{F_Y}(U\cap Y),\quad |U|\le d,
       \label{eq:tables}\\
 \lam(F_X\sqcup F_Y)&=\min\{\lam(F_X),\lam(F_Y)\}.
       \label{eq:minimum}
\end{align}
The conclusions iterate over any finite number of factors.
\end{theorem}
\begin{proof}
Call the right side of~\eqref{eq:tensor} \(V_K\). Choose a basis of
\(R^X_d\) adapted to its filtration and to \(W^X\). At level \(a\)
extend the basis of \(W^X\cap R^X_{a-1}\) to one of \(W^X\cap R^X_a\),
then complete the existing list to a basis of \(R^X_a\). Start with
\(R^X_{-1}=0\). Newly chosen vectors of \(W^X\) are independent modulo
\(R^X_{a-1}\), so this construction retains the earlier basis vectors.
Call the vectors chosen inside \(W^X\) marked, and assign every vector
its level of entry. Do the same for \(Y\).
Products whose levels sum to at most \(d\) form a basis of the joint
space \(R_d\). This follows from the tensor basis in
Section~\ref{sec:closure} by changes of basis preserving each filtration.
The products with a marked factor span \(V_K\).

All input exclusions belong to \(V_K\). For multiplication by an
\(X\)-indicator \(\delta\), expand \(f\in V_K\) as
\(\sum_j f_j\otimes g_j\) in the adapted \(Y\)-basis. If \(g_j\)
enters at level \(b_j\), then \(f_j\in R^X_{d-b_j}\). If
\(\delta f\in R_d\), expand it in the same filtered product basis.
Uniqueness of coefficients in the full tensor product gives
\(\delta f_j\in R^X_{d-b_j}\).
For every unmarked \(g_j\), we have \(f_j\in W^X\), hence
\(\delta f_j\in W^X\). The other terms have a marked \(Y\)-factor.
This proves closure in \(X\), and closure in \(Y\) follows symmetrically.

A joint tuple indicator is a pure tensor. Its image modulo \(V_K\) is
the tensor of the two unmarked parts, because the change of basis
does not increase filtration weights. This image vanishes exactly when
one factor belongs to its own consequence space. The criterion is
independent of \(K\), proving the transfer rule. Minimality now gives
the inclusion of the joint closure in \(V_K\).

Conversely the joint closure contains both component closures by
replaying their derivations. For \(f\in W^X\cap R^X_a\) and
\(g\in R^Y_b\), expand \(g\) in tuple indicators. Each product with
\(f\) can be formed one factor at a time within \(a+b\le d\).
This gives the reverse inclusion. Apply the tuple criterion to general
scopes and to the empty scope to obtain the two remaining formulas.
\end{proof}

The intersection \(W^X\cap R^X_a\) in~\eqref{eq:tensor} uses all
low-weight consequences obtained at level \(d\), including those
whose derivations temporarily need more than \(a\) coordinates.
As a numerical consequence, let \(q_F(t)\) be the dimension of the
image of \(R_t\) in \(R_d/W_{K,d}(F)\) minus that of \(R_{t-1}\).
Counting unmarked pairs gives
\begin{equation}\label{eq:convolution}
 q_{F_X\sqcup F_Y}(t)=\sum_{a=0}^t q_{F_X}(a)q_{F_Y}(t-a),
 \qquad 0\le t\le d .
\end{equation}

\subsection{Trees with a field chosen at each leaf}

For case analysis the coordinates are Boolean bits. A clause is a
relation forbidding its falsifying row. For a one-hot encoding, queries
are on the actual bits of the encoding and the baseline bounds its
clause widths. A node of a binary decision tree queries an unassigned
bit and has one child for each value. A partial assignment \(\rho\)
may stop at level \(d\ge r\) if
\begin{equation}\label{eq:stop}
                 \min_{K\in S}\sfld{K}(F|_\rho)\le d .
\end{equation}
No transfer is used inside this test. Different leaves may pass in
different fields. Assign rank zero to a leaf and assign a node with
child ranks \(a,b\) the rank
\[
          \sigma(a,b)=\max\{a,b,1+\min(a,b)\}.
\]
Equal ranks therefore increase by one. Write \(R_{S,d}(F)\) and
\(L_{S,d}(F)\) for minimum rank and minimum leaf count over trees with
all leaves passing~\eqref{eq:stop}. These minima may use different trees.
Set
\[
                 \kap(F)=\min\{d\ge r:R_{S,d}(F)\le d\}.
\]
We take a minimum over the empty set to be infinite. On satisfiable
inputs a solution follows a path that cannot stop, so all three
quantities are infinite. On an inconsistent \(n\)-bit input,
\begin{equation}\label{eq:half}
              \kap(F)\le \max\{r,\lceil n/2\rceil\}.
\end{equation}
Indeed, at the displayed level \(d\), query any \(\max(0,n-d)\)
bits. The resulting tree has depth at most \(d\). Each leaf has
at most \(d\) unassigned bits, so every field detects by
Lemma~\ref{lem:local}.

Restricting a tree to fixed values and removing
the answered queries preserves the stopping property by
Lemma~\ref{lem:guard} and cannot increase rank or leaf count.

\begin{theorem}[Independent case profiles]\label{thm:profiles}
Each of \(R_{S,d},L_{S,d},\kap\) on a disjoint conjunction equals
the minimum of its values on the components. This holds after every
partial assignment.
\end{theorem}
\begin{proof}
By~\eqref{eq:minimum} in each single field, a product node may stop
exactly when one factor may stop. A tree for that factor suffices.
In the other direction, label each leaf of a product tree by a factor
on which it can stop. At each node we extract a tree for one factor
under its current restriction, with both rank and leaf count at
most those of the subtree rooted there. The leaf labels start the induction. At a query in \(X\), keep any extracted \(Y\)-tree from either
child if one exists. The query has not changed its input. Otherwise
retain the query and attach the two extracted \(X\)-trees. Interchange
the roles for a query in \(Y\). This never increases either resource
since \(\sigma\) is monotone and dominates both arguments. The level
test for \(\kap\) therefore passes exactly when it passes in a factor.
\end{proof}

\subsection{Conditioning on a separator}

Fix a decomposition \(\cM\) of \(F\) into modules \(F_j\) on
\(X_j\), \(1\le j\le m\), where \(m\ge1\). Use the same baseline
\(r\) for all modules and their restrictions. The \(X_j\) cover \(X\) and each constraint is assigned to a module containing its scope. Fix a boundary \(B\subseteq X\)
containing all shared coordinates. The interiors
\(I_j=X_j\setminus B\) are disjoint. Put \(B_j=X_j\cap B\) and
\(F_j^a=F_j|_{a|_{B_j}}\) for \(a\in D_B\). For a measure \(p\) write
\[
                  m_p(a)=\min_j p(F_j^a).
\]
For rank and leaf count we suppress the subscripts \(S,d\) on \(p\).

\begin{theorem}[Separator bounds]\label{thm:sep}
Let \(F\) be inconsistent. For \(p=\lam\), and on Boolean inputs
also for \(p=R_{S,d}\) or \(\kap\),
\begin{equation}\label{eq:sep}
        \max_a m_p(a)\le p(F)\le |B|+\max_a m_p(a).
\end{equation}
For leaf count the bounds are
\[
           \max_a m_L(a)\le L_{S,d}(F)\le \sum_a m_L(a).
\]
\end{theorem}
\begin{proof}
After fixing \(a\) the modules are independent. Restriction and the
two minimum laws give all the lower bounds. Put
\(\ell=\max_a m_{\lam}(a)\). At each \(a\) a module detects at
level \(\ell\). Replay its derivation in \(F|_a\), then apply
Lemma~\ref{lem:guard} to \(F\) with the full guard on \(B\).
This yields \(e_{B,a}\) at level \(\ell+|B|\).
Their sum is \(1\). For the tree bounds, query \(B\) first and attach
a best component tree at each leaf. This adds at most \(|B|\) to the
largest attached rank and sums the leaf counts. For \(\kap\), use
level \(k=\max_a m_{\kap}(a)\) for these attachments. Raising the
budget to \(k+|B|\) can only help the stopping test.
\end{proof}

\section{Gluing across arbitrary interfaces}\label{sec:glue}

Instead of enumerating the full boundary, compute just the information
visible to each module. Write \(b_j=|B_j|\), \(b=\max_j b_j\) and
\(r'=\max\{r,b\}\). Choose \(d_j\ge\max\{r,b_j\}\) and set
\[
       P_j=C^{F_j}_{d_j}(B_j),\qquad T=\bigwedge_j P_j .
\]
Here \(P_j\) is used as a relation on \(B_j\), and \(T\) is a system
on \(B\) with baseline \(r'\). A rejected row is certified by the
module closure. A surviving row need not have a satisfying extension.
If any module detects, the corresponding relation is empty.

For \(U\subseteq X\), define
\begin{equation}\label{eq:activation}
 V(U)=(U\cap B)\cup\bigcup_{j:U\cap I_j\ne\varnothing} B_j,
 \qquad \mu(h)=\max_{|U|\le h}|V(U)|.
\end{equation}
The set \(V(U)\) includes the boundary coordinates already in \(U\)
and all interfaces touched through a private coordinate of \(U\).
For instance, with \(B_1=\{p,q\}\), \(B_2=\{q,r_0\}\), a term
using just one private coordinate from each module activates
three boundary coordinates. In general each coordinate contributes
at most \(\max\{1,b\}\) to the union, giving
\(\mu(h)\le\min\{|B|,\max\{1,b\}h\}\).

In the next theorem \(h\) is a trial level. The table \(G(U)\)
combines two tests on a proposed row. First find a surviving boundary
row on \(V(U)\). Then check its compatibility with the proposed
private values in each active module. The same boundary row
must work for all active modules in this test.

\begin{theorem}[Gluing and two-sided table control]\label{thm:glue}
Fix \(h\ge r\). Assume that all module levels \(d_j\) and the boundary
level \(d_B\) on \(T\) fail to detect, where
\begin{equation}\label{eq:budget}
 d_j\ge h+b_j,\qquad d_B\ge\max\{r',\mu(h)\}.
\end{equation}
Then \(F\) fails to detect at \(h\). For \(|U|\le h\) put
\(U_j=U\cap I_j\). Let \(G(U)\) consist of those \(c\in D_U\) for
which there is a row \(z\in C^{T}_{d_B}(V(U))\) such that
\begin{align}
 z|_{U\cap B}&=c|_{U\cap B}, \nonumber\\
 (z|_{B_j},c|_{U_j})&\in C^{F_j}_{d_j}(B_j\cup U_j)
                  \quad\text{whenever }U_j\ne\varnothing .
             \label{eq:glue-test}
\end{align}
For every \(D_0\ge\max\{d_B,\max_j d_j, |U\cup V(U)|\}\) we have
\begin{equation}\label{eq:sandwich}
                 C^F_{D_0}(U)\subseteq G(U)\subseteq C^F_h(U).
\end{equation}
\end{theorem}

\begin{proof}
We first prove the right inclusion in~\eqref{eq:sandwich}.
In each field we build a space containing the level-\(h\)
consequences of \(F\) but excluding \(1\). The crucial point is that
the spaces must agree on which tuple indicators they contain.

\hl{Quotients indexed by boundary rows}
Fix \(K\). Write \(W^j=W_{K,d_j}(F_j)\) and \(W^B=W_{K,d_B}(T)\).
For \(a\in P_j\) define
\[
 N_{j,a}=\{g\in R_{K,h}(I_j):e_{B_j,a}g\in W^j\}.
\]
This subspace excludes \(1\). It is closed under multiplication by
an interior indicator whenever the result stays in \(R_{K,h}(I_j)\),
because the guarded result stays within \(h+b_j\).
Set \(H_j=R_{K,h}(I_j)\) and let \(u_j\) be its constant \(1\).
Choose a complement of \(N_{j,a}\) in \(H_j\) containing \(u_j\),
by extending a basis of \(N_{j,a}\) first by \(u_j\) and then to a
basis of \(H_j\). Let \(\phi_{j,a}\) be projection onto this complement
along \(N_{j,a}\). For \(a\notin P_j\) use the identity map.
Thus every map fixes \(u_j\), and on surviving rows the kernel
is exactly \(N_{j,a}\). This realizes the row quotients inside
one space without choosing any satisfying assignments.

\hl{The map before taking the boundary quotient}
Put \(H=\bigotimes_j H_j\). Send an elementary tensor of total weight
at most \(h\) to the \(H\)-valued function on \(D_B\) given by
\begin{equation}\label{eq:phi}
 \widehat\Phi\left(f_B\otimes\bigotimes_j f_j\right)(z)
       =f_B(z)\bigotimes_j\phi_{j,z|_{B_j}}(f_j).
\end{equation}
At each \(z\) this is a tensor product of linear maps restricted to
the total filtration, so it is well defined. For a basis product of
support \(U\) every scalar coefficient is local on \(V(U)\), since
an unused interior contributes only \(u_j\). Thus for an arbitrary
\(f\in R_{K,h}(X)\) each coefficient lies in \(R_{K,\mu(h)}(B)\).
This last assertion is a bound on a span. The coefficients need not
each be local on one small set.

Let \(A_K\) be the kernel of
\[
 R_{K,h}(X)\xrightarrow{\ \widehat\Phi\ }
 R_{K,d_B}(B)\otimes H
 \longrightarrow \big(R_{K,d_B}(B)/W^B\big)\otimes H .
\]
The image of \(1\) is \([1]\otimes\bigotimes_j u_j\ne0\).

\hl{Multiplication without a spare level}
Suppose \(f\in A_K\) and \(\delta f\in R_{K,h}(X)\) for an indicator
at \(i\). All scalar coefficients of \(\widehat\Phi(f)\) lie in \(W^B\).
If \(i\in B\), the new coefficients are simply their products by
\(\delta\). They are in the boundary budget by~\eqref{eq:phi} applied
to the output, so boundary closure suffices. Constant multipliers
are immediate.

Now let \(i\in I_j\) and \(\delta\) be nonconstant. Define
\[
 E_\delta=\{g\in R_{K,h}(I_j):\delta g\in R_{K,h}(I_j)\}.
\]
On the image of \(E_\delta\) under \(\phi_{j,a}\), the prescription
\begin{equation}\label{eq:partial}
        M_a\phi_{j,a}(g)=\phi_{j,a}(\delta g)
\end{equation}
is well defined. On a surviving row two representatives in
\(E_\delta\) with the same image differ by an element of \(N_{j,a}\).
Their products still differ by an element of this subspace. On a
rejected row the map is injective. Extend it linearly to \(H_j\), separately for
each \(a\). No assertion about multiplying outside \(E_\delta\) is needed.

By Lemma~\ref{lem:top}, every basis product on \(U\) occurring in
\(f\) satisfies \(|U\cup\{i\}|\le h\). In particular its \(j\)th
factor belongs to \(E_\delta\). Thus \(\widehat\Phi(\delta f)(z)\)
is obtained by applying \(M_{z|_{B_j}}\) in the \(j\)th factor to
\(\widehat\Phi(f)(z)\). Each matrix entry is a function of \(B_j\).
To use this identity we must justify multiplying an \emph{entire}
old coefficient by an arbitrary function of \(B_j\).

Expand the multiplier in tuple indicators on \(B_j\). For each
successive prefix of a tuple product, the summand of the old
coefficient arising from support \(U\) stays local on
\[
                V(U)\cup B_j=V(U\cup\{i\}),
\]
a set of cardinality at most \(\mu(h)\). Hence the entire coefficient
stays inside the boundary budget at each step. Rule (ii) applies to
the coefficient itself, even though individual summands need not
belong to \(W^B\). Linear combination proves that the new coefficients
lie in \(W^B\). Thus the two bounds in~\eqref{eq:budget} suffice throughout
the multiplication step.

\hl{Tuple indicators and the input constraints}
For \(e_{U,c}\) all coefficients before taking the quotient are local
on the same set \(V(U)\). By~\eqref{eq:zero} its image in the quotient
is nonzero exactly when the tensor in~\eqref{eq:phi} is nonzero at
some row of \(C^T_{d_B}(V(U))\). That row projects into \(P_j\) at
each active module. A pure tensor is nonzero exactly when all its
factors are nonzero. By the definition of \(N_{j,a}\), this gives
\[
                      e_{U,c}\notin A_K\quad\Longleftrightarrow\quad
                      c\in G(U).
\]
The criterion is independent of \(K\), proving synchronization.

A forbidden row of \(F_j\) meeting \(I_j\) cannot satisfy
\eqref{eq:glue-test}, since the combined module row would extend
that forbidden row. For an input contained in \(B_j\) every extension
to \(B_j\) is excluded from \(P_j\). Projectivity of the boundary
tables therefore excludes the original row as well. We have checked
all three rules. Minimality gives \(W_{K,h}(F)\subseteq A_K\), proving
nondetection and the right inclusion in~\eqref{eq:sandwich}.

\hl{The reverse comparison}
At \(D_0\) all local derivations can be replayed globally. Their
boundary exclusions supply the premises for replaying the boundary
closure. If this global level detects, the left inclusion is automatic.
Otherwise extend a surviving row on \(U\) to \(U\cup V(U)\) by
projectivity. Its projection to \(V(U)\) survives the boundary test
and the combined local rows survive in their modules. This witnesses
membership in \(G(U)\).
\end{proof}

\section{Consequences for one-pass computation}\label{sec:one}

At a common level \(d\ge r'\) put \(T(d)=\bigwedge_j C_d^{F_j}(B_j)\).
Define \(\tau=\tau_S(F;\cM)\) to be the least such \(d\) at which
some module detects or \(T(d)\) detects at level \(d\). Use
\(\tau=\infty\) if there is no such \(d\). The test is monotone because
surviving tables shrink with increasing levels.

\begin{corollary}[One-pass comparison]\label{cor:one}
For \(h=\lam(F)<\infty\),
\[
        h\le \tau\le\max\{h+b,\mu(h)\}\le\max\{h+b,bh\}.
\]
If \(F\) is satisfiable then \(\tau=\infty\).
\end{corollary}
\begin{proof}
A successful test replays globally at its own level. At the middle
upper bound both stages cannot fail by Theorem~\ref{thm:glue}.
For the last inequality use~\eqref{eq:activation}, including \(b=0\).
Soundness deals with a solution.
\end{proof}

The quotient tensor used to prove the bound need never be constructed
by the test. At a given \(d\) its two stages require time polynomial in
\[
              2+N+\sum_j T_d(|X_j|)+T_d(|B|),
\]
where \(N\) includes the module description. Only exclusions on
\(B_j\) pass from module \(j\) to the boundary. Each stage may itself
use many transfers between fields.

\begin{corollary}[Exact solution projections]\label{cor:exact}
Let \(Q_j=\pi_{B_j}\sol(F_j)\) and \(T^{\rm ex}=\bigwedge_j Q_j\),
of baseline \(r'\). For inconsistent \(F\) we have
\[
           \lam(T^{\rm ex})\le\max\{r',\mu(\lam(F))\}.
\]
If every rejected row \(a\notin Q_j\) satisfies
\(\lam(F_j|_a)\le c\) with \(c\ge r\), then
\[
           \lam(F)\le\max\{c+b,\lam(T^{\rm ex})\}.
\]
\end{corollary}
\begin{proof}
A solution of the projected system extends independently in the
interiors. For the first bound put \(h=\lam(F)\) and take
\(d_j\ge\max\{|X_j|,h+b_j\}\). The full module tables are exact:
the indicator of a row with no extension is a sum of excluded full indicators, and
evaluation protects the other rows. If a module detects, the boundary
has an empty relation and detects at \(r'\). Otherwise apply
Theorem~\ref{thm:glue} with \(d_B=\max\{r',\mu(h)\}\).
For the second bound lift each rejected fiber by
Lemma~\ref{lem:guard} and replay the boundary proof.
\end{proof}

\begin{corollary}[Tree decompositions of the boundary]\label{cor:tree}
Suppose \(B\) has a tree of bags of size at most \(t\), each
\(B_j\) is contained in a bag, and the bags containing any particular
variable form a connected subtree.
Then \(\tau\le\max\{t,h+b\}\) for \(h=\lam(F)<\infty\).
\end{corollary}
\begin{proof}
If the test failed at this level, choose a surviving root row and
extend along the tree by equality of projections onto intersections.
Connectedness makes the choices consistent. The resulting assignment
\(a\) satisfies all summaries. If any \(F_j^a\) detected at \(h\),
lifting its contradiction would exclude the chosen interface row by
level \(h+b_j\). Thus no component detects. By
Theorem~\ref{thm:tensor}, \(F|_a\) fails to detect at \(h\),
contrary to restriction. A join tree takes the scopes themselves
as bags, giving \(t\le b\).
\end{proof}

\section{Examples and sharpness}\label{sec:sharp}

\subsection{Small interfaces and a cyclic boundary}

\begin{example}[A one-bit loss]\label{ex:bit}
Return to the two modules in the introduction, with \(r=2\) and
\(B=\{x\}\). In every field the first module's level-two space is
\[
              \Span\{x-xa,\ x-xb,\ ab\}.
\]
Indeed the three leading quadratic supports are distinct. By
Lemma~\ref{lem:top}, multiplication by an indicator at a bit is
admissible only on the span of the generators mentioning that bit.
It keeps or kills each of those generators. There are no nonzero
unary consequences. On a pair, only the generator on that pair can
occur in a local consequence, so the excluded rows are the same in
every field. This proves equality with the synchronized closure.
Both values of \(x\) survive, although \(x=1\) has no witness.
The boundary test therefore fails. Globally \(1-x\) is a premise.
Multiplying it by \(1-a\) and adding \(x(1-a)\) gives \(1-a\),
and similarly one obtains \(1-b\). Now
\(1=(1-a)+a(1-b)+ab\) is available within level two. Consequently \(\lam=2\) and \(\tau=3\).
\end{example}

\begin{example}[A tight separator]\label{ex:colour}
Let \(H\) require a proper three-coloring of \(K_4\), using one
three-valued coordinate per vertex and baseline two. Then
\(\lam(H)=3\) over any field list. To see failure at two, take the
span of the forbidden same-color pair indicators. On each pair these
are diagonal matrices. A diagonal \(3\times3\) matrix of the form
\(a_i+b_j\) is zero, since the off-diagonal equations force all
\(a_i\) equal and all \(b_j\) their negatives. Thus the weight-two
projection is injective on each diagonal subspace. Distinct pairs
have distinct supports. As in Example~\ref{ex:bit}, the span is
closed under admissible multiplication and its only pair exclusions
are the forbidden rows. It excludes \(1\).

At three, every triple must use all three colors. For any fixed color,
the sum of its indicators over any triple equals one modulo the
consequence space. Subtracting two such equations shows that the
indicators at any two vertices agree. Multiply their difference by
one of them and use the forbidden pair to exclude that color at
that vertex. Summing over colors detects. Fixing one vertex leaves
a triangle on two available colors. For either of these colors,
on each edge the two indicators sum to one modulo the level-two
space. Subtracting incident edge equations forces equality of the
other two indicators, giving the same contradiction. Thus
\(\ell=2\) and \(\ell+|B|=3\) in~\eqref{eq:sep} for a one-vertex
separator. For a shared separator take two copies of \(H\) meeting
only at that vertex. Identifying corresponding vertices maps any
derivation back to \(H\) at the same level, since tuple indicators
map to zero or to tuple indicators and no support grows. Thus the
width is still three, and fixing the shared vertex again gives two.
\end{example}

For a cyclic application, make the four vertices the boundary, put
each inequality in its own boundary-only module and attach one
private copy to each vertex by an equality in a separate module.
At the trial level \(h=2\) we have \(\mu(h)=2\) because each private coordinate
activates just its own vertex. Use levels four for inequalities,
three for copies and two for the boundary. All module summaries
are exact, and the boundary is \(H\), which has no solution but
does not detect at two. Theorem~\ref{thm:glue} shows that the eight
coordinates together still do not detect at two. The boundary
calculation uses no common coloring of the four vertices.

\begin{example}[Both table inclusions can be strict]\label{ex:strict}
Take two disjoint copies of the first module in Example~\ref{ex:bit},
on \((x,a,b)\) and \((y,c,d)\), without either pin. Use the first
as one module with interface \(\{x\}\). Split the second into three
boundary-only modules, one per clause, so \(B=\{x,y,c,d\}\).
At the trial level \(h=2\) we have \(\mu(h)=2\). Use local levels three for the first
module and four for each of the other three, and boundary level two.
The first summary forces \(x=0\). The other summaries are precisely
the three clauses of the second copy. Hence both values of \(y\)
survive the boundary test. By~\eqref{eq:tables}, for \(U=\{x,y\}\),
\[
  C^F_4(U)=\{(0,0)\}\ \subsetneq\
  G(U)=\{0\}\times\bits\ \subsetneq\ C^F_2(U)=\bits^2 .
\]
Thus even a satisfiable system can have strict inclusions on the
same scope in~\eqref{eq:sandwich}.
\end{example}

\subsection{The cost of a large interface}

The lower bound uses the small-cut argument of Buss, Grigoriev,
Impagliazzo and Pitassi~\cite[Theorem 8]{BGIP}. We use the balanced
cut parameter of Ben-Sasson and Wigderson~\cite{BW}. The corresponding
half-cut bound for ordinary polynomial calculus over one field on
multigraphs is also recorded in~\cite{CSLT}. Here we must check
functional multiplication and show that all the fields exclude
the same rows. A collection of single-field lower bounds alone
would not justify this last step.

Let \(G\) be a connected simple cubic graph on \(m\) vertices with
\(|\partial A|\ge\eta |A|\) whenever \(|A|\le m/2\), with
\(\eta>0\) fixed. Here \(\partial A\) denotes the edges with exactly one
endpoint in \(A\). Infinite families with a common \(\eta>0\)
exist~\cite{HLW}. The parameter \(m\) ranges over their orders.
Write
\[
      w(G)=\min_{m/3\le |A|\le 2m/3}|\partial A|.
\]
Using the smaller side of a cut gives \(w(G)\ge\eta m/3\).

Replace each edge by \(t\ge1\) parallel edges. Put a Boolean bit on
each new edge, and prescribe parity \(b_v\) on the star of each
vertex \(v\), where \(\sum_v b_v=1\bmod 2\).
Denote the system by \(H_{m,t}\), using one relation on each star.
It is inconsistent since every bit is counted twice.

\begin{lemma}[Parallel edges]\label{lem:bundle}
If every field in \(S\) has odd characteristic, then, with
baseline \(3t\),
\[
              \lam(H_{m,t})\ge\left\lceil t\,w(G)/2\right\rceil
              \ge \eta mt/6 .
\]
\end{lemma}
\begin{proof}
It suffices to prove failure at every level \(d\ge3t\) with
\(2d<t\,w(G)\). If there is no such level the baseline suffices.
All cuts below are in the multigraph, whose minimum balanced cut
has size \(t\,w(G)\).
For each \(K\in S\) write \(\chi_A=(-1)^{\sum_{e\in A}x_e}\)
as a function over \(K\). The characters
with \(|A|\le d\) are a basis of \(R_d\) by the two-element
coordinate basis \(\{1,1-2x_e\}\).

Group these indices into classes modulo cuts. If
\(A\triangle A'=\partial U\), there is a unique choice of side
\(U=U_{AA'}\) with \(|U|<m/3\). Indeed the cut has at most \(2d\)
edges, too few for both sides to have at least \(m/3\) vertices.
Connectivity gives uniqueness up to complement. For three equivalent
indices, the symmetric difference of their three small sides is
empty because its cut is empty and their union misses a vertex.
Consequently the signs
\[
           s(A,A')=(-1)^{\sum_{v\in U_{AA'}} b_v}
\]
compose multiplicatively within a class.

For each class \(C\) choose \(A_C\) and send
\(\chi_A\) to \(s(A,A_C)v_C\), with the \(v_C\) linearly independent.
Call the map \(Q\). Clearly \(Q(1)\ne0\). For \(f,x_e f\in R_d\),
also \(\chi_{\{e\}}f\in R_d\). Translation by \(\{e\}\) permutes
the full character basis, so every translated term present still
has weight at most \(d\). Pairwise differences and their small cut
sides are unchanged. A zero signed sum in each class therefore
remains zero, since translation preserves equivalence and the ratio
of any two signs within the class. This proves the multiplication rule for \(\ker Q\)
since both bit indicators are linear combinations of \(1,\chi_{\{e\}}\).

A forbidden indicator \(p\) at vertex \(v\) is supported on its
star \(A_v\) and satisfies \(\chi_{A_v}p=(-1)^{1-b_v}p\).
Translating each of its terms by \(A_v\) stays on the star, and
the small cut side is \(\{v\}\). Hence
\(Q(\chi_{A_v}p)=(-1)^{b_v}Q(p)\), giving \(Q(p)=0\).

It remains to check transfer between fields. For a row \(a\)
on \(U\) with \(|U|\le d\), expand
\[
   e_{U,a}=2^{-|U|}\sum_{A\subseteq U}
                   (-1)^{\sum_{e\in A}a_e}\chi_A .
\]
In a class \(C\) meeting \(2^U\), choose \(A_0\in C\cap 2^U\).
The indices of this class in the sum are precisely
\(A_0\triangle D\) for cuts \(D\subseteq U\).
These cuts form a group \(L\) under symmetric difference.
By the sign composition rule, the ratio of the signed contribution
for \(A_0\triangle D\) to that for \(A_0\) is
\[
              (-1)^{\sum_{e\in D}a_e}\,s(D,\varnothing).
\]
This is a character of \(L\). Indeed the small side for a pair
depends only on the symmetric difference, so
\(s(D\triangle D',\varnothing)=s(D,D')=
s(D,\varnothing)s(D',\varnothing)\).
If any ratio equals \(-1\), translation by that cut pairs opposite
terms. Otherwise the sum of ratios is \(|L|\), a power of two.
Hence whether the coefficient vanishes is independent of the
odd characteristic.
The kernels of the maps \(Q\) obey all three rules and omit \(1\),
as required.
\end{proof}

\begin{theorem}[Multiplicative loss on cyclic networks]\label{thm:sharp}
For each \(G\) above and every integer \(t\ge2\) there is a Boolean
system \(F\) of arity three with satisfiable modules, \(b=3t\), and
the following exact identities for every field list \(S\).
\begin{equation}\label{eq:bundleidentity}
        \lam(F)=\lam(H_{m,1}),\qquad
        \tau=\lam(H_{m,t}).
\end{equation}
The baselines for \(F,H_{m,1},H_{m,t}\) are \(3,3,3t\), respectively.
If all fields have odd characteristic, then
\(\lam(F)=\Theta(m)\) and \(\tau=\Theta(mt)\), uniformly in \(t\).
If some field has characteristic two, \(\lam(F)=3\) and \(\tau=3t\).
\end{theorem}
\begin{proof}
Use one module at each vertex. Each edge of \(G\) carries a shared
bundle \(x_1,\ldots,x_t\). At each endpoint use the same order to
compute its parity by
\[
     z_1=x_1,\qquad z_i=z_{i-1}\mathbin{\oplus}x_i
             \quad (2\le i\le t).
\]
Here \(z_1\) is just notation. Each \(z_i\) for \(i\ge2\) is private
to the endpoint and the edge. At vertex \(v\) impose parity \(b_v\)
on the three final outputs. Every module is satisfiable. Its exact
projection is the corresponding star relation of \(H_{m,t}\).
Each shared bit occurs at exactly its two endpoints. A join tree
would have to contain every edge of \(G\), which is impossible.

\hl{The global calculation}
First set \(x_2,\ldots,x_t\) to zero on every edge and identify
each remaining bit and each output in that bundle with a single bit
of \(H_{m,1}\). The forbidden gate indicators become zero and the
vertex inputs become those of \(H_{m,1}\). This substitution never
increases support. A multiplier becomes an indicator or a constant,
and a tuple indicator becomes zero or another tuple indicator.
Hence the substitution preserves every derivation rule, proving
\(\lam(H_{m,1})\le\lam(F)\).

Conversely the two endpoints can prove agreement of their outputs
at level three. In each field the gate relation gives the consequence
\(z_i-z_{i-1}-x_i+2z_{i-1}x_i\), since it vanishes on every allowed
gate tuple. Subtract the two endpoint consequences to get
\[
     (z_i-z_i')-(1-2x_i)(z_{i-1}-z_{i-1}').
\]
The second term is a consequence by induction and one bit
multiplication, starting with \(z_1=z'_1\). Choose one final output
per edge as representative. In each forbidden vertex indicator,
replace the three factors successively by those on the representatives.
Each change is a signed output difference times two other indicators,
available within level three. We can therefore replay the derivation
for \(H_{m,1}\) on the representatives in the original system.

\hl{The boundary calculation}
Every module already has its exact projection at level \(3t\).
To see this, work first in any odd-characteristic field and write
\(\chi_y=1-2y\) for a bit \(y\). The vertex consequence is the product
of its three output characters minus \((-1)^{b_v}\). A gate supplies
\(\chi_{z_i}-\chi_{z_{i-1}}\chi_{x_i}\). Replace one output in
the product by its two inputs by subtracting this gate consequence
times the remaining factors. Each character multiplication is a
linear combination of the identity and a bit multiplication. With
\(q\) factors before a replacement, each expanded term uses at
most \(q+1\le3t\) coordinates. This bound concerns individual terms, since the
unexpanded gate identity can involve both its inputs and its output.
The final star consequence is nonzero
on every forbidden star row, so these rows are excluded by
Lemma~\ref{lem:local}. Soundness protects every allowed row.

In characteristic two, sum the linear parity equations of the gates
and the vertex. Each private gate output occurs twice and cancels,
leaving the star parity equation directly. Thus in
all cases the boundary calculation is precisely the test on
\(H_{m,t}\) from its baseline onwards. This proves~\eqref{eq:bundleidentity}.

For odd characteristics combine Lemma~\ref{lem:bundle} with full
enumeration on the \(3mt/2\) edge bits, also taking \(t=1\) for
the first identity. In characteristic two the sum of all star
equations yields \(1\) at the baseline, because each bit occurs twice
and the total charge is odd.
\end{proof}

For the odd-characteristic family, \(\tau/h=\Theta(b)\) even as
\(h\) tends to infinity. In particular \(\tau/b\) is unbounded,
so the interface arity alone cannot account for the loss.
The construction has \(3mt/2\) shared bits and \(3m(t-1)\)
private bits. No relation between \(t\) and \(m\) is required.

\begin{proposition}[Additive loss on a join tree]\label{prop:guard}
For every \(b\ge1\) the additive loss \(b\) in
Corollary~\ref{cor:tree} is attained over \(\F_3\) with two
satisfiable Boolean modules.
\end{proposition}
\begin{proof}
Take \(H=H_{m,1}\) with minimum detecting level \(h\ge b+3\) by
Lemma~\ref{lem:bundle}. Introduce \(b\) boundary bits with one chosen
assignment \(a\) and indicator \(e=e_{B,a}\). The first module requires
\(H\) only when \(e=1\), so the forbidden indicators are \(ep\)
for forbidden inputs \(p\) of \(H\). The second module pins the bits
to \(a\) by units. Use baseline \(r=b+3\), which leaves the width
of \(H\) equal to \(h\). Restriction gives global width at least
\(h\). Conversely \(1-e\) follows from the pins by enumeration on
\(B\), and \(p=ep+(1-e)p\) is available at \(r\). Thus the global
width is \(h\).

At any \(r\le d<h+b\), the space
\(e\,W_{K,d-b}(H)\) is an admissible obstruction for the first module,
using baseline three inside \(H\). Indeed multiplication on the
boundary kills or preserves \(e\). For a nonzero interior function
\(g\), multiplication by \(e\) increases its support degree by exactly
\(b\), by the tensor basis and the nonzero top term of \(e\).
This proves closure for the interior multipliers. The space excludes
\(e\), so the first module keeps \(a\) and both summaries are jointly
satisfiable. At \(h+b\) the first module excludes \(a\) by lifting.
Thus \(\tau=h+b\). Here the input arity is allowed to depend on \(b\).
\end{proof}

Corollaries~\ref{cor:one} and~\ref{cor:tree}, Theorem~\ref{thm:sharp}
and Proposition~\ref{prop:guard} together prove Theorem~\ref{thm:main}.

\section{Localizing the cost of case analysis}\label{sec:transfer}

A small interface for each module does not bound the total size of
the boundary. Querying the entire boundary as in
Theorem~\ref{thm:sep} may therefore lose the full rank of a proof.
We query the interfaces of large modules only. The other modules
are small enough to reconstruct their summaries at the leaves.

\subsection{Charging the leaf proofs}

In this section \(F\) is an inconsistent CNF on \(n\) bits, with
input width at most \(r\). Write a relation on bits as one clause
per forbidden row. Remove tautologies and repeated literals. Use
polynomial calculus with resolution (PCR) over \(K\in S\)
as in~\cite{ABRW}. A line \(f\) means \(f=0\). The axioms for each bit are
\[
            x^2-x,\qquad \bar x^2-\bar x,\qquad x+\bar x-1.
\]
A clause gives the monomial for its falsifying row, using \(x\)
for value one and \(\bar x\) for value zero. One can take a linear
combination of two previous lines (possibly the same line twice)
or multiply a line by one formal variable. There is no automatic Boolean simplification. A refutation
ends in \(1\). Its cost is the sum over written lines, including used
premises, of one plus the number of nonzero monomials after expansion.
A line may be reused. We count neither unused premises nor the lengths
of variable indices.

For a case tree, add the number of nodes to the sum of the costs
of the PCR refutations at its leaves, each for the CNF restricted
by its branch. Let \(\Cse(F)\) be the minimum of this total.
Here the leaves carry actual proofs, without the stopping test
\eqref{eq:stop}. Each leaf chooses one field and has no degree limit. There is no
communication between leaves. Restriction does not increase cost.
Prune answered queries, evaluate fixed bits and their twins,
drop zero lines and reuse a line when a multiplier becomes one.
A remaining scalar multiple can be obtained by a linear combination.
As with rank, a tree or proof using a subset of the premises works
for the full conjunction.

\subsection{A threshold for the large modules}

Let \(P_j\supseteq\pi_{B_j}\sol(F_j)\) be any sound summaries for
which \(T=\bigwedge_j P_j\) is inconsistent. We retain baseline
\(r\) for modules and their restrictions and \(r'=\max\{r,b\}\)
for \(T\). For an integer \(s\ge r'\) define
\begin{align*}
 J_s&=\{j:|X_j|>s\},\qquad
 D_s=\bigcup_{j\in J_s} B_j,\qquad q=|D_s|,\\
 \cA_s&=\{T\}\ \cup\
 \{F_j|_a:j\in J_s,\ a\in\bits^{B_j}\setminus P_j\}.
\end{align*}
Every member of \(\cA_s\) is inconsistent. These are problems on at
most \(n\) original bits. Writing \(g=|J_s|\), we have
\(q\le bg\) and \(n\ge q+g(s+1-b)\) by disjointness of the interiors.
Multiplying the second inequality by \(b\) gives
\(bn\ge bq+q(s+1-b)\). This also holds for \(b=0\). Thus
\begin{equation}\label{eq:count}
                    q\le\left\lfloor\frac{bn}{s+1}\right\rfloor .
\end{equation}

\begin{theorem}[Localization at a threshold]\label{thm:localize}
For every \(d\ge s\),
\begin{align}
 R_{S,d}(F)&\le q+\max_{A\in\cA_s}R_{S,d}(A),\label{eq:rankloc}\\
 L_{S,d}(F)&\le 2^q\max_{A\in\cA_s}L_{S,d}(A).\label{eq:leafloc}
\end{align}
The charged cost satisfies
\begin{equation}\label{eq:costloc}
 2+\Cse(F)\le 7(s+1)2^{s+q}\max_{A\in\cA_s}(2+\Cse(A)).
\end{equation}
\end{theorem}

\begin{proof}
Query \(D_s\) first. If the answers violate a large module's
summary, attach a tree for the corresponding restricted module.
Its remaining variables are private. Otherwise every large
summary is satisfied. Attach a tree for \(T\) restricted by the answers
already obtained. At a leaf of this tree the remaining boundary
premises all come from modules with at most \(s\) bits.

Consider one such premise, a forbidden row on the unfixed part of
an interface. In its module every completion of this row, consistent
with the branch, falsifies an original clause by soundness of the
summary. The indicator of each completion follows by multiplying
that clause's restricted falsity indicator by the missing factors.
Sum these indicators to obtain the row. This needs level at most
\(s\) and works in the field selected at the leaf. Thus we can replay
the single-field stopping test on \(T\) in \(F\) at level \(d\).
The first \(q\) queries give the bounds on rank and leaf count.

For the cost bound repeat the construction with minimum-cost trees.
Fix a premise from a small module at a leaf. The branch and the
premise row together fix its whole interface, leaving precisely
\(p=|I_j|\le s\) private bits. Derive each of the \(2^p\) completion
monomials from one falsified clause. Writing its restricted premise
and multiplying by at most \(s\) missing factors costs at most
\(2(s+1)\) per completion.

Collapse pairs \(Mx,M\bar x\) to \(M\) by subtracting
\(M(x+\bar x-1)\) from their sum. The twin axiom and its at most
\(s-1\) multiplications cost at most \(4s\), and the sum and
difference cost at most \(3+2\). Thus replacing one written premise
costs at most
\[
 2(s+1)2^p+(4s+5)(2^p-1)\le 7(s+1)2^p .
\]
This also covers \(p=0\). If a restricted clause has several sources,
choose just one. The replacement is needed only for lines actually
used. Thus \(7(s+1)2^s\) times the original cost bounds the entire
attached tree, including its nodes. Sum over the \(2^q\) branches
and add \(2^q-1\) initial query nodes to obtain~\eqref{eq:costloc}.
\end{proof}

\begin{corollary}[Two scales of localization]\label{cor:scales}
If \(k=\kap(F)>r'\), then with \(s=k-1\) there is an \(A\in\cA_s\)
satisfying
\begin{equation}\label{eq:near}
          \kap(A)\ge k-\left\lfloor bn/k\right\rfloor .
\end{equation}
With \(s=\max\{r',\lceil\sqrt{bn}\rceil\}\) we have
\begin{equation}\label{eq:log}
 \log_2(2+\Cse(F))\le
 \max_{A\in\cA_s}\log_2(2+\Cse(A))
       +2\sqrt{bn}+O(r'+\log(2+n)).
\end{equation}
If \(w=k-\lfloor bn/k\rfloor>r'\), any witness
to~\eqref{eq:near} has at least \(2w-1\) bits.
The rank and cost bounds may select different problems.
\end{corollary}
\begin{proof}
Minimality gives \(R_{S,k-1}(F)\ge k\).
By~\eqref{eq:rankloc} some member has rank at least \(k-q\)
at this level. If its case-rank width were smaller than \(k-q\),
monotonicity of the stopping rule would contradict this rank bound.
Apply~\eqref{eq:count}. For~\eqref{eq:log}, take logarithms
in~\eqref{eq:costloc} and use \(q\le\sqrt{bn}\) at the chosen
threshold. For \(b=0\) we have \(q=0\). The bit count follows from~\eqref{eq:half}
since each witness has baseline at most \(r'\).
\end{proof}

\subsection{What linear case rank implies for proof cost}

We give the two estimates needed to interpret~\eqref{eq:near}.
The first is a restriction argument in the spirit of the
size--degree method~\cite{IPS}. It uses the surviving rows of one
field directly, so its parameter is the functional level of
Definition~\ref{def:closure}.

\begin{lemma}[Cost at a failed level]\label{lem:cost}
On \(m>0\) bits, suppose that the single field \(K\) fails to
detect a CNF at \(d\ge2r\). Put \(t=\lfloor(d+1)/2\rfloor\)
and \(u=d-t\). Every PCR refutation over \(K\) costs at least
\(\exp(t(u+1)/(2m))\).
\end{lemma}
\begin{proof}
Starting at the empty row, maintain a surviving assignment \(a\) on
\(J\) of size at most \(t\). Besides substituting its values, fix each
other bit whose value is unique among surviving extensions to
\(J\cup\{i\}\). These tables exist since \(t+1\le d\).
Call the substitution \(\sigma\). Projectivity shows
that fixed values persist as the row grows. Evaluate every monomial
occurrence of the proof as a Boolean function after substitution.
It is zero or an indicator on the distinct remaining bits it mentions.
Call it bad if it is nonzero and mentions more than \(u\) free bits.

While a bad occurrence remains, for at most \(t\) steps choose a
uniform free bit and a uniform value. Both answers give surviving
extensions. Recompute the fixed bits. A current bad occurrence is
killed with conditional probability at least \((u+1)/(2m)\), and
no new one can become bad. The probability that a given occurrence
remains bad is therefore at most \(\exp(-t(u+1)/(2m))\).
If the cost were less than the stated bound, a union bound over
the original occurrences would give a surviving row with none bad.

Fix this row and write \(e=e_{J,a}\). For each line \(f\), the
function \(e\sigma(f)\) now belongs to \(R_d\), since
\(|J|+u\le d\). In fact it belongs to the single-field consequence
space. The Boolean axioms vanish. For an input of scope \(U\),
every surviving row on \(J\cup U\) agreeing with \(a\) respects
the forced values there and satisfies the input. Use~\eqref{eq:zero}
since \(|J|+r\le d\). Linear combinations lift immediately, and
a multiplication becomes a constant or one indicator multiplication
whose result is already in \(R_d\). The final line yields \(e\),
contradicting survival.
\end{proof}

For \(k=\kap(F)\ge2r+1\), apply the lemma at \(d=k-1\).
Every case proof either has rank at least \(k\), hence at least
\(2^k\) leaves by induction on the tree, or has a leaf failing
\eqref{eq:stop}. Such a leaf has at least one unassigned bit and
fails in its chosen field. Since \(k\le n\) in this range,
\begin{equation}\label{eq:exp}
          \Cse(F)\ge\exp\left(\frac{\lfloor k^2/4\rfloor}{2n}\right).
\end{equation}
A complete assignment tree with one falsified premise at every leaf
costs \(O(2^n)\).

\hl{Exchange at bounded width}
In a clause exchange proof a field may publish a clause by giving
a PCR refutation of the inputs, previously published clauses and
unit assumptions falsifying that clause. Charge that refutation and
one plus the clause length. Later use of the clause costs a premise
line. Let \(\I\) denote the minimum total cost through publication
of the empty clause.

\begin{lemma}\label{lem:compile}
For fixed \(d,S\), if \(\lam(F)\le d\), then \(\I(F)\) is polynomial
in \(n+1\).
\end{lemma}
\begin{proof}
Represent functions by multilinear polynomials in the positive bits.
The level algorithm in Section~\ref{sec:closure} has polynomially
many operations for fixed \(d\), after deleting duplicate clauses
(there are at most \(T_d(n)\) distinct clauses, with \(D=2\)).
In a single field, convert each falsity monomial to this form by
replacing \(\bar x\) by \(1-x\) using multiples of the twin axioms.
Simulate a multiplier by multiplying by \(x\), or subtracting this
product from the original line. Reduce each square by a multiple of
\(x^2-x\). All provisional monomials have degree at most \(d+1\),
and higher terms than \(d\) disappear in the final multilinear
representative by admissibility. Each operation, including reduction
by termwise multiples of axioms, costs a polynomial in \(n+1\).

At the first required transfer of a row, replay the operations of its
source field up to this point with earlier messages as premises.
Reverse the twin replacements to get the row monomial. Under the
falsifying units each of its factors equals one by the twin axioms,
so successive substitutions give \(1\). Publish the exclusion.
There are at most \(T_d(n)\) different messages, and each replay uses
only one polynomial-length prefix. Earlier certificates are never
copied into a replay. Apply the same procedure to the final \(1\).
\end{proof}

\begin{theorem}[A localized separation]\label{thm:separation}
Fix \(S,r,b\). Suppose that on a family of inconsistent CNFs with
\(n\to\infty\) we have \(\lam(F)=O(1)\) and \(\kap(F)=\Omega(n)\).
Then there is a module, a module restricted by a rejected row, or
the boundary system at the first successful one-pass level, denoted
by \(A\), such that
\[
 \lam(A)=O(1),\qquad \kap(A)\ge\kap(F)-O(1),\qquad
 \I(A)=n^{O(1)},\qquad \Cse(A)=2^{\Theta(n)}.
\]
The number of variables of \(A\) is \(\Theta(n)\).
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:one}, \(\tau=O(1)\). If a module detects there,
use it as \(A\). A case tree for that module works for the entire
input at the same baseline. Otherwise take \(P_j=C_\tau^{F_j}(B_j)\).
The boundary system detects at \(\tau\), and every rejected row gives
a restricted module detecting at that level by Lemma~\ref{lem:guard}.
Now~\eqref{eq:near} loses at most \(\lfloor bn/\kap(F)\rfloor=O(1)\).
Apply~\eqref{eq:half} in both cases to obtain the variable count.
Lemma~\ref{lem:compile}, \eqref{eq:exp} and the complete tree give
the cost claims.
\end{proof}

Theorem~\ref{thm:separation} is conditional. It locates a given
separation and does not assert its existence. The witness may be as
large as \(F\). For example, if all clauses are nonempty, take \(B=X\)
and one module per clause on its own scope. Each module reports
exactly its clause, so \(T=F\).

The two comparisons have different scopes. The one-pass width bound
applies to arbitrary finite domains and counts support in coordinates.
Cost localization counts original Boolean queries and all written
leaf certificates. With fixed interface and clause widths, the latter
comparison loses \(O(\sqrt n)\) in logarithmic cost even for repeated
boundary scopes. No bound on the sum of module sizes is required.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\Needspace{9\baselineskip}
\begingroup\small\linespread{0.97}\selectfont
\phantomsection
\endgroup
\end{document}